\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{xcolor}
\usepackage{enumitem}

\usepackage[round,authoryear]{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\hypersetup{
  pdftitle={Long runs of smooth integers and the cost of simultaneous factorization},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}

\newcommand{\Z}{\mathbb Z}

\newcommand{\e}{\mathrm e}

\title{Long runs of smooth integers and the cost of\\ simultaneous factorization}
\author{Mark Kim\thanks{\small{Corresponding author e-mail: m7db@mail.ru}}\\\small{Independent researcher}\\[0.5ex]}
\date{December 28, 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $L(n)$ be the largest $r$ for which every prime divisor of
$n(n+1)\cdots(n+r-1)$ is less than $\sqrt n$. I prove that
\[
           \limsup_{n\to\infty}\frac{L(n)}{\sqrt{\log\log n}}
                          \ge \sqrt{18/5}.
\]
The starting point can be prescribed up to a relative error
$\exp(-(\log X)^\delta)$, with $\delta$ depending on the desired
run length. The construction uses two exceptional shifts at which
ordinary cyclotomic factorization replaces a quadratic splitting
argument. For fixed $0<\alpha<1/2$ I obtain runs of $n^\alpha$-smooth
integers of length $(C_\alpha-o(1))\log_4 n$, where $\log_4$ denotes
four iterations of the natural logarithm and
$C_\alpha=\max\{1/\log(1/(2\alpha)),\,2/\log(1/\alpha)\}$.
I determine the corresponding minimum degree, on a triple logarithmic
scale, for translated monomials subject to a height bound. Without
that bound, a smaller leading constant for the degree would give
primitive $abc$ triples of unbounded quality.
\end{abstract}

\noindent\textbf{Keywords:} smooth numbers; consecutive integers; quadratic characters; cyclotomic fields.

\noindent\textbf{2020 Mathematics Subject Classification:} 11N25, 11L40, 11R18.

\section{Introduction}

Let $P^+(m)$ denote the largest prime divisor of $m>1$, and put
$P^+(1)=1$. An integer $m$ is $y$-smooth if $P^+(m)\le y$.
I use natural logarithms and write $\log_1 x=\log x$ and
$\log_{j+1}x=\log(\log_j x)$.

\citet[p.~69]{EG} asked whether there are infinitely many $n$ for
which $P^+(n)<\sqrt n$ and $P^+(n+1)<\sqrt{n+1}$.
For longer strings a natural choice is to keep the same cutoff
throughout. For $n\ge2$ set
\[
 L(n)=\max\{r\in\mathbb Z_{\ge0}: P^+(n+j)<\sqrt n
                                   \text{ for }0\le j<r\}.
\]
\citet[Theorem~1.1]{K} obtained a lower bound of $1$ for the
limit superior of $L(n)/\sqrt{\log_2 n}$. I replace $1$ by
$\sqrt{18/5}$, lower the cutoff slightly, and locate the starting
point near any sufficiently large real $X$.

\begin{theorem}\label{main}
Fix $0<c<\sqrt{18/5}$, $0<\delta<1-5c^2/18$ and $0<\lambda<\log 2$.
For every sufficiently large $X$, put $r=\lfloor c\sqrt{\log_2 X}\rfloor$.
There is an integer
\begin{equation}\label{window}
             X\le n\le X+X\exp(-(\log X)^\delta)
\end{equation}
such that
\begin{equation}\label{smooth}
             \max_{0\le j<r}P^+(n+j)<n^{1/2-\lambda/(2r)} .
\end{equation}
In particular $\displaystyle\limsup_{n\to\infty}
 L(n)/\sqrt{\log_2 n}\ge\sqrt{18/5}$.
\end{theorem}

\begin{theorem}\label{inter}
Fix $0<a<1/2$, $c>0$, $0<\delta<1$ and $0<\lambda<\log(1/a)$.
For $r=\lfloor c(\log_2 X)^a\rfloor$ and every sufficiently large $X$,
some integer $n$ satisfies \eqref{window} and \eqref{smooth}.
\end{theorem}

\begin{theorem}\label{fixed}
For $0<\alpha<1/2$ put
\[
  \mu_\alpha=\min\left\{\log\frac1{2\alpha},\frac12\log\frac1\alpha\right\},
  \qquad C_\alpha=1/\mu_\alpha .
\]
Fix $0<b<C_\alpha$ and $0<\delta<1$. For every sufficiently large
$X$ there exists $n$ satisfying \eqref{window} such that
\[
      P^+(n+j)< n^\alpha\qquad (0\le j<\lfloor b\log_4 X\rfloor).
\]
\end{theorem}

The number of starting points in \eqref{window} in \cref{main}
is at least $\exp((\log X)^\tau)$ for each fixed
$0<\tau<1-5c^2/18$ and all sufficiently large $X$.
In \cref{inter,fixed} any fixed $0<\tau<1$ is allowed.

For comparison, \citet[Theorem~1]{BW} obtained
$\lfloor\log_4 m/\log(3/\alpha)\rfloor$ consecutive
$m^\alpha$-smooth integers starting at $m+1$ for infinitely many $m$.
Their Theorem~2 also treats pairs of linear forms with opposite
constant terms. In \cref{fixed} such pairs give the larger
coefficient for $\alpha<1/4$. For $\alpha>1/4$ it pays instead
to put a separate square root in a cyclotomic field at each index.
For the related question of placing a run of \emph{fixed} length in
$[N/2,N]$ for every sufficiently large $N$, see \citet{Yang}.

The paired construction also gives a varying threshold. If
$r=r(X)\to\infty$ and $r=o(\log_4 X)$, then for any fixed
$0<\delta<1$ there is an $n$ in \eqref{window} with
\begin{equation}\label{variable}
 \max_{0\le j<r}P^+(n+j)
 \le n^{\exp(-(2-o(1))\log_4 X/r)} .
\end{equation}
For instance, for $\kappa>0$ and $0<b<2/\kappa$ one may take
$r=\lfloor b\log_4 X/\log_5 X\rfloor$ with threshold
$n^{1/(\log_4 X)^\kappa}$.

\subsection{How much degree does the construction require?}

A factorization into polynomials of small degree gives an upper
bound on the prime factors of a large specialization, provided the
coefficients are controlled. In the terminology of \citet{BFMW},
this is a question of polysmoothness. Here I restrict the substitution
to a translated monomial and require it to work simultaneously for
$r$ consecutive translates. The restriction matters: bounds on the
degree needed by this method are not bounds on $L(n)$.

For $a,b\in\mathbb Q$, $a\ne0$, consider $F(T)=aT^k+b$.
For $0<\theta<1$ the degree test at length $r$ means
\begin{equation}\label{test}
 \max_{0\le i<r}\max_{f\mid F(T)+i}\deg f\le\theta k ,
\end{equation}
where $f$ ranges over nonconstant irreducible factors over $\mathbb Q$.
The integer $k$ is positive.
Write $b=A/B$ in lowest terms with $B>0$, and set
$H=\max_{0\le i<r}|A+iB|$. There is no bound on $a$. I take the minimum of an empty set
of degrees to be $+\infty$. The harmless cutoff $k\ge16$ below
keeps the iterated logarithms defined.
For fixed $0<\alpha<1/2$ and $D>0$ let $K_{\alpha,D}(r)$ be the
least $k\ge16$ passing \eqref{test} with $\theta=\alpha$ for some
$a,b$ with $H\le\exp(\exp(r^D))$.
Write $K_\alpha(r)$ for the same minimum without the height condition.

For positive coprime integers $u,v$ and $w=u+v$, the quality of
the triple is $\log w/\log\operatorname{rad}(uvw)$, where
$\operatorname{rad}(m)=\prod_{p\mid m}p$.
The $abc$ conjecture asserts that for every $\epsilon>0$ only
finitely many primitive triples have quality greater than $1+\epsilon$.

\begin{theorem}\label{phase}
Fix $D>0$ and $0<\alpha_0<1/2$. Uniformly for $0<\alpha\le\alpha_0$,
\[
               \log_3 K_{\alpha,D}(r)=(1+o(1))r\mu_\alpha
                       \qquad(r\to\infty).
\]
The same conclusion holds for $K_\alpha(r)$ if there exists an
absolute upper bound for the qualities of all primitive triples. In particular
this last assertion follows from $abc$.
\end{theorem}

At the endpoint let $K_{1/2}(r)$ be the unrestricted minimum for
$\theta=1/2$. The next bounds concern the degree test, not the
largest prime factors at individual specializations.

\begin{theorem}\label{endpoint}
The following bounds hold:
\[
 \limsup_{r\to\infty}\frac{\log K_{1/2}(r)}{r^2}\le\frac5{18}
 \quad\text{unconditionally},\qquad
 \liminf_{r\to\infty}\frac{\log K_{1/2}(r)}{r^2}\ge\frac14
 \quad\text{under }abc.
\]
The conditional lower bound holds even with
$\theta=1-\Delta_r$, where $\Delta_r=\exp(-(\log r)^{1/7})$.
If there are examples for this weaker test with $r\to\infty$ and
$\log k=o(r^2)$, there are primitive triples of unbounded height
and quality at least $6/5-o(1)$.
\end{theorem}

Taking $k\le(\log X)^{1+o(1)}$, the conditional bound gives
$r\le(2+o(1))\sqrt{\log_2 X}$ at the endpoint. No such restriction
is asserted for a different polynomial family or for factors of
large degree that take smooth values.

There is a second transition, this time in the size of the gain
below the square root in \eqref{smooth}. For $r>\lambda>0$ write $J_\lambda(r)$ for the least degree $k\ge16$
passing \eqref{test} with $\theta=(1-\lambda/r)/2$; write
$J_\lambda^*(r)$ for the minimum subject to $H\le e^r$.

\begin{theorem}\label{gain}
For every fixed $\lambda>0$,
\[
 e^\lambda\le\liminf_{r\to\infty}\frac{\log_2 J_\lambda^*(r)}{\log r}
 \le\limsup_{r\to\infty}\frac{\log_2 J_\lambda^*(r)}{\log r}
 \le\max(2,e^\lambda).
\]
The same bounds hold for $J_\lambda(r)$ under bounded quality.
Under $abc$, both $\log_2 J_\lambda(r)/\log r$ and
$\log_2 J_\lambda^*(r)/\log r$ tend to $\max(2,e^\lambda)$.
\end{theorem}

In particular the degree exponent for $\lambda\ge\log 2$
is determined unconditionally with $H\le e^r$.

For the half-degree test, \cref{exact} gives a finite criterion
at each rational shift with $H\le\exp(3r/10)$, for degrees below
$\exp(r^2)$. In \cref{crt} I obtain the constant $5/18$ for a
different quantity, the optimal balance between the step and the
reciprocal density of admissible intercepts. At $H\le\exp(5r/18)$
I also give a list of at most $\exp((1/12+o(1))r)$ candidate shifts.
The gap between $1/4$ and $5/18$ in \cref{endpoint} remains open.

\subsection{Why two exceptions help}

For an arithmetic progression $d_i=C+(i-s)B$ my aim is to make
$(M-d_i)/B$ integral and smooth for all $i$. For a single shift
$d_i$, a representation $M=d_i(d_i a_i^2)^{D_i}$ permits a
factorization in a cyclotomic field. If $D_i$ is odd and the field
$\mathbb Q(\zeta_{D_i})$ contains $\sqrt{d_i}$, the resulting
exponent is at most $\varphi(D_i)/(2D_i)$, up to a small error.
At two indices I give up this extra factor of two. There I can
choose $D_i$ independently of $d_i$, with $\varphi(D_i)/D_i<1/2$.
The freedom to choose these two exponents changes the size of the
progression that is needed.

Write $\mathrm{sf}(d)=\prod_{v_p(|d|)\ {\rm odd}}p$ for $d\ne0$.
I choose shifts $d_i$ in arithmetic progression with step $B$.
For pairwise coprime shifts one must put all primes up to $r/2$
in the step. If only the squarefree parts are pairwise coprime,
every odd prime up to $r/3$ must still divide $B$: among three
successive multiples of $p$ at most one is divisible by $p^2$
when $p\nmid B$.

I exempt two indices from this disjointness condition. For
$hr<p\le r/3$, where $1/4<h<1/3$, one occurrence is at an
exceptional index and a second has valuation two. For $r/3<p\le r/2$
it suffices to put one occurrence at the other exceptional index.
The primes up to $hr$ contribute $(h+o(1))r$ to $\log B$.
The congruences on the initial term cost
\[
           \big(2(1/3-h)+1/6+o(1)\big)r.
\]
Balancing the two gives $h=5/18$. For the primes just above $r/2$
I allow a small further increase in the step. Averaging over a prime
dilation handles the other primes up to $r$ without inserting
their product into the modulus for the initial term.

Throughout, $p$ and $\ell$ in products or sums over primes denote
primes, $\omega(q)$ counts distinct prime factors, $\varphi$ is
Euler's totient, and $\mu$ is the M\"obius function. The letter
$\zeta_q$ denotes a primitive $q$-th root of unity. All asymptotic
estimates allow dependence on the fixed parameters of the statement
in which they occur.

\section{A short twisted character sum}

Write $\e(t)=\exp(2\pi i t)$ and let $\chi_q(m)=(m/q)$ denote
the Jacobi symbol for odd squarefree $q$, with $\chi_1=1$. The argument below uses
differencing by divisors of the modulus, as in \citet{GR}.

\begin{lemma}\label{char}
Fix $0<\eta<1/100$ and put $H=\exp(\eta r)$. Let $q$ be odd and
squarefree, $H^{1/2}\le q\le e^r$, with all but at most one of its
prime divisors at most $r$ and the remaining one at most $2H$.
For any real $\xi$ and any interval $I$ of $N\ge H^7$ consecutive integers,
\[
   \frac1N\left|\sum_{m\in I}\chi_q(m)\e(\xi m)\right|
                         \ll_\eta e^{-\kappa r}
\]
for some $\kappa=\kappa(\eta)>0$.
\end{lemma}

\begin{proof}
Put $J=\lfloor H^2\rfloor$. Choose a divisor $q_0$ between $H^{1/2}$
and $J$, starting with the exceptional prime if present and multiplying
by small primes until reaching $H^{1/2}$. This is possible for
large $r$ since $\max(2H,rH^{1/2})\le J$. Split $q/q_0$ into blocks
$q_1,\ldots,q_k$ of size at most $J$ by the same rule, allowing a
smaller final block. Then $k=O_\eta(1)$. If $k=0$, append a single
block $q_1=1$ so that at least one differencing step is taken.

Write $\langle\cdot\rangle$ for the mean on $I$. If $|F|,|G|\le1$
and $G$ is periodic of period $d\le J$, averaging translations by
$ud$, $1\le u\le J$, followed by Cauchy--Schwarz gives
\[
 |\langle GF\rangle|^2
 \ll J^2/N+1/J+
 \frac1J\sum_{v=1}^J
    |\langle F(m+vd)\overline{F(m)}\rangle|.
\]
In detail, replace $F(m)$ in the mean by
$J^{-1}\sum_{u=1}^J F(m+ud)$ at a cost $O(Jd/N)$ using periodicity
of $G$. On applying Cauchy--Schwarz, the diagonal contributes at
most $1/J$. For a pair of different translates, moving the smaller
translate back to the original interval costs $O(Jd/N)$; each
positive difference occurs at most $J$ times.

Use the factors of periods $q_1,\ldots,q_k$ in order. At each step
all translates belonging to the next period together form $G$.
The exponential in $F$ becomes constant in $m$ after the first step.
Iteration and Jensen's inequality bound the $2^k$-th power of the
absolute mean in the lemma by $O_k(J^2/N+1/J)$ plus $O_k(1)$ times
the average over $1\le v_i\le J$ of
\[
 \left|\left\langle\chi_{q_0}\left(
   \prod_{S\subseteq\{1,\ldots,k\}}
   \left(m+\sum_{i\in S}v_iq_i\right)\right)\right\rangle\right|.
\]
Completion costs $O(q_0/N)$. In the complete mean the local factors
at primes $p\mid q_0$ have absolute value at most $2^k/\sqrt p$
by the character sum bound of \citet{Weil}, unless two subset sums
coincide modulo $p$. In the latter case use the trivial bound $1$.

The local absolute values are nonnegative functions of the shift
vector modulo $p$. Since $J\ge q_0$, the box average of their product
is at most $2^k$ times its complete average modulo $q_0$.
The latter factors by the Chinese remainder theorem. At each $p$ the
collision probability is $O_k(1/p)$, since each equality is a nontrivial
linear condition with a unit coefficient. Thus the average of the
absolute complete means is
\[
 \ll_k C_k^{\omega(q_0)}q_0^{-1/2}
          \le \exp(o(r))H^{-1/4},
\]
where $\omega(q_0)\le\pi(r)+1=o(r)$. Since $J^2/N\le H^{-3}$, $q_0/N\le H^{-5}$ and
$k=O_\eta(1)$, taking the $2^k$-th root gives the stated saving.
\end{proof}

\section{A progression with two exceptional indices}

\begin{proposition}\label{shifts}
Fix $0<\eta<1/100$ and put $h=5/18$, $s=\lfloor hr\rfloor$,
$t=\lfloor r/3\rfloor$. For all sufficiently large $r$ there
exist integers $B,C$ such that
\[
 d_i=C+(i-s)B,\qquad 1<d_i\le \exp((h+11\eta)r)\quad(0\le i<r).
\]
Here $8\mid B$, $C$ is a square unit modulo $B$, and the
$\mathrm{sf}(d_i)$ for $i\notin\{s,t\}$ are pairwise coprime.
Every prime up to $s$ divides $B$. In addition
\begin{equation}\label{loss}
 \sum_{\substack{r(\log r)^2<p\le r^2/\log r\\p\mid\prod_i d_i}}
                      \frac1p=o(1).
\end{equation}
\end{proposition}

\begin{proof}
Put $H_0=e^{\eta r}$, $T=H_0^{10}$, and define products over primes by
\[
 B_0=8\prod_{3\le p\le s}p\!
          \prod_{r/2<p\le(1/2+\eta)r}p,\quad
 U=\prod_{s<p\le t}p,\quad V=\prod_{t<p\le r/2}p,\quad
 W=\prod_{(1/2+\eta)r<p\le r}p .
\]
Let $L=U^2V$ and choose $0\le R<L$ by
\[
     R\equiv-p\pmod{p^2}\quad(p\mid U),\qquad
     R\equiv s-t\pmod p\quad(p\mid V).
\]
For a prime $b\in[H_0,2H_0]$ put $B=B_0b$, let $R_b$ be
the least nonnegative residue of $BR$ modulo $L$, and take
\begin{equation}\label{centre}
                   C=R_b+Lu,\qquad T/2<u\le T .
\end{equation}
The prime number theorem gives
$\log B=(h+2\eta+o(1))r$, $\log L=(h+o(1))r$ and
$\log C=(h+10\eta+o(1))r$. In particular $rB=o(C)$, which gives
both size assertions uniformly in $i$.

Require $C$ to be a square unit modulo $B$. For $p\mid U$ the
multiples of $p$ are at $s,s+p,s+2p$ only: $s-p<0$, $s+2p<r$ and
$s+3p\ge r$. The first and last have valuation one, and $d_{s+p}$
is divisible by $p^2$. I exclude $p^3\mid d_{s+p}$, a single class
of $u\bmod p$ for each $b$ since $v_p(L)=2$.
For $p\mid V$ the multiples are at $t,t+p$ only.
For $p\mid W$ impose
\begin{equation}\label{arc}
       s-C(B_0 b)^{-1}\bmod p\ \in
       J_p=\{r-p,r-p+1,\ldots,p-1\}.
\end{equation}
These are exactly the residue classes occurring once in $[0,r-1]$,
and $|J_p|/p\ge 2\eta$. Since $(C,B)=1$, every common prime
of two terms divides the difference of their indices. For $p\mid U$
the index $s$ is exceptional and the valuation at $s+p$ is even;
for $p\mid V$ the index $t$ is exceptional. Thus each prime occurs
in at most one ordinary squarefree part.

\subsection*{Counting the square units and the interval conditions}

Write $P=B_0/8$ and let $\mathcal B$ be the primes in $[H_0,2H_0]$.
Let $l$ be $1$, a prime dividing $U$, or a prime from
\eqref{loss}. Prescribe $u\equiv u_b\bmod l$, with a possibly
different residue for each $b$.
I count pairs $(b,u)$ satisfying this congruence, \eqref{arc} and
the square unit condition, without yet excluding valuation three
or higher. Uniformly the count is
\begin{equation}\label{local}
 \frac{|\mathcal B| T}{16l}\,
 2^{-\omega(P)-1}\frac{\varphi(P)}{P}
 \prod_{p\mid W}\frac{|J_p|}{p}\ (1+o(1)).
\end{equation}
Define $F$ on $\Z/W\Z$ to indicate the conditions
$s-B_0^{-1}v\bmod p\in J_p$ for all $p\mid W$. Then \eqref{arc}
has weight
\[
 F(\bar b C)=\sum_{0\le A<W}f_A\e(A\bar b C/W),\qquad
                      b\bar b\equiv1\bmod W .
\]
The Chinese remainder theorem and the geometric sum estimate give
\[
 f_0=\prod_{p\mid W}|J_p|/p,\qquad
 \sum_A|f_A|\le\prod_{p\mid W}O(\log(2p))=e^{o(r)} .
\]
Indeed up to phase and permutation the local coefficients are
those of an interval, bounded by one at zero and by $O(1/|j|)$ for
$0<|j|\le p/2$.

Impose $C\equiv1\bmod 8$, one class of $u$ since $L$ is odd.
At odd primes the square unit weight is
\[
 \mathbf 1_{b\nmid C}\,2^{-\omega(P)-1}
 \sum_{q\mid Pb}\chi_q(C)
     \sum_{\substack{d\mid P/(q,P)\\d\mid C}}\mu(d).
\]
Indeed the local weight at an odd $p\mid Pb$ is
$(\mathbf 1_{p\nmid C}+\chi_p(C))/2$. Expand the product, using
$\chi_p(C)=0$ when $p\mid C$. At the prime $b$ the factor
$\mathbf 1_{b\nmid C}$ may be pulled outside the entire sum.
Dropping the initial indicator costs $O(T/H_0+1)$ per $b$ since
$b\nmid L$ and the remaining weight is bounded by one.
There are at most $2\cdot3^{\omega(P)}=e^{o(r)}$ pairs $(q,d)$. For $d>H_0^{1/2}$ the
total cost per $b$ is at most $e^{o(r)}(TH_0^{-1/2}+1)$ since
$(d,L)=1$. For the other divisors the three conditions modulo
$8,l,d$ put $u$ in a progression of step $8ld$ and length
$T/(16ld)+O(1)\ge H_0^7$. The corresponding $C$ have step
$K_0=8ldL$, a unit modulo $q$. In particular if
$C=C_0+K_0m$ then
$\chi_q(C)=\chi_q(K_0)\chi_q(m+C_0\overline{K_0})$,
where $K_0\overline{K_0}\equiv1\bmod q$.
For $q\ge H_0^{1/2}$, \cref{char} with $H=H_0$ therefore applies
to every Fourier mode, since the accompanying phase is linear in $m$. Here $q\le Pb<e^r$. The total error is
$O_\eta(|\mathcal B|T e^{-\kappa' r})$ for some $\kappa'>0$.

For $q<H_0^{1/2}$ one has $q\mid P$, independent of $b$.
When $A=0$, terms with $q>1$ give error $O(q)$ per progression
by periodicity. The term $A=0$, $q=1$ gives the main term of
\eqref{local} on summing $\mu(d)/d$ over $d\mid P$; restoring
the large divisors costs $O(e^{o(r)}TH_0^{-1/2})$ per $b$.
The main term is $|\mathcal B|T e^{-o(r)}$.

\subsection*{Nonzero modes with small conductor}

Fix $A\ne0$, $q,d,l$ as above with $q,d\le H_0^{1/2}$. Splitting
into $q$ classes removes the character. The new step in $C$ is
$K=8ldLq$, a unit modulo $W$. Write $AK/W\equiv a/w\bmod1$ in
lowest terms with $1\le a<w$; thus $w>1$ and $w\mid W$. If
$\|a\bar b/w\|\ge H_0^{-2}$, where $\|\cdot\|$ denotes distance to the
nearest integer, the geometric sums together are $O(qH_0^2)$.

Otherwise $bm=a+jw$ with $0<|m|<w/H_0^2$ for some integers $m,j$.
Since $b\le2H_0$, the integer $j$ is either zero or $-1$ for large $r$.
Each $a+jw$ is nonzero and of size at most $W$, so it has at most
$O_\eta(1)$ prime factors at least $H_0$, as $\log W=O(r)$.
Thus only $O_\eta(1)$ primes $b$ are exceptional for these fixed
parameters. The initial point, including its dependence on $R_b$
and $u_b$, does not enter this estimate. The total over $b$ is
$O_\eta(|\mathcal B|H_0^{5/2}+T)$ before multiplication by $|f_A|$.
After summing over modes and small $q,d$, the ratio of this
error to the main term is
\[
 \ll_\eta e^{o(r)}
   \left(\frac{H_0^{5/2}}{T}+\frac1{|\mathcal B|}\right)=o(1)
\]
by the Fourier norm bound and $|\mathcal B|\asymp H_0/\log H_0$.
This proves \eqref{local} uniformly in $l$ and the residues $u_b$.

\subsection*{Removing the exceptional residue classes}

Dividing \eqref{local} by its instance with $l=1$ gives the
proportion $(1+o(1))/l$ for any one prescribed class. Thus the
proportion lost to the excluded classes modulo
$p\mid U$ is at most $(1+o(1))\sum_{p\mid U}1/p=o(1)$.
For each prime $l$ in \eqref{loss}, at most $r$ classes of $u$
modulo $l$ for each $b$ cause a divisibility. The mean loss in
\eqref{loss} before the exclusions is at most
$(1+o(1))r\sum_{m>r(\log r)^2}m^{-2}=o(1)$, hence remains $o(1)$
afterwards. This proves the proposition.
\end{proof}

\begin{example}\label{ex:sixty}
For $r=60$, take $s=16$, $t=20$, $B=7327320$ and $C=36264622079449$.
The table lists the indices of multiples and their valuations.
\[
\begin{array}{c|c|c}
 p& i & v_p(d_i)\\ \hline
 17&16,33,50&1,2,1\\
 19&16,35,54&1,2,1\\
 23&20,43&1,1\\
 29&20,49&1,1
\end{array}
\]
Every other prime divides at most one shift. After removing indices $16$ and $20$, each listed prime occurs
in just one squarefree part.
This illustrates the local conditions, not the asymptotic size bound.
\end{example}

\section{Two factorizations and a common specialization}\label{factorsection}

Suppose $d_i=C+(i-s)B>0$ for $0\le i<r$, where $C$ is a square
unit modulo $B$ and $8\mid B$. I distinguish a set of exceptional
indices, possibly empty, and call the other indices ordinary.
For each ordinary index let $D_i$
be an odd multiple of $\mathrm{sf}(d_i)$. At exceptional indices
allow arbitrary odd $D_i$. Require all $D_i$ to be pairwise coprime.
Set $Q=\prod_iD_i$ and choose even integers $2Q\le e_i<4Q$ with
$e_i\equiv1\bmod D_i$ and $e_i\equiv0\bmod D_j$ for $j\ne i$.
The prescribed residues give one class modulo $Q$, with exactly
one even representative in $[2Q,4Q)$ since $Q$ is odd. Put
\[
 M_0=\prod_i d_i^{e_i},\qquad M(z)=M_0z^{2Q},\qquad E=\sum_i e_i .
\]
Then $E=1+k'Q$ for some integer $k'$ and $M_0\equiv C^E\bmod B$.
Choose $w$ with $w^2\equiv C\bmod B$ and impose
$z\equiv w^{-k'}\bmod B$. Then
$M(z)\equiv C^{1+k'Q}w^{-2k'Q}\equiv C\bmod B$,
without any coprimality assumption on $Q$ and $\varphi(B)$.
Write $d_*=d_{r-1}$. The translates of
$F(z)=(M(z)-d_*)/B$ are precisely $(M(z)-d_i)/B$ in reverse order.

Fix $i$ and write $d=d_i$, $D=D_i$. Since $e_i\equiv D+1\bmod 2D$
and $2D\mid e_j$ for $j\ne i$, one has
\[
           M(z)=d(da(z)^2)^D,\qquad a(z)=a_0 z^{Q/D},
           \quad a_0\in\mathbb Z_{>0}.
\]
Explicitly,
\[
 a_0=d_i^{(e_i-D-1)/(2D)}\prod_{j\ne i}d_j^{e_j/(2D)} .
\]
All exponents here are nonnegative integers. The identity uses
powers of the whole shifts, so it remains valid when two shifts
have a common prime.

At an ordinary index, $d\equiv1\bmod8$ gives
$\mathrm{sf}(d)\equiv1\bmod8$. The quadratic Gauss sum gives
$\sqrt d\in\mathbb Q(\zeta_D)$, with the square case immediate.
As in \citet[Lemma~2.1]{K}, all roots of $Z^{2D}-d^D$ lie in
that field, being $\sqrt d$ times the $2D$-th roots of unity with
$D$ odd. Each monic irreducible factor $f$ has integer coefficients
and degree $m\le\varphi(D)$. The factors $a(z)^m f(1/a(z))$
have product $1-(da(z)^2)^D$ and absolute values at most
$(1+a(z)\sqrt d)^m$ for positive $z$.

At an exceptional index, use instead
$\prod_{e\mid D}\Phi_e(da(z)^2)=(da(z)^2)^D-1$.
Here $\varphi(e)\le\varphi(D)$, and each factor has absolute value
at most $(1+da(z)^2)^{\varphi(e)}$. Define
\[
 \rho_i=
 \begin{cases}
  \varphi(D_i)/(2D_i),&i\text{ ordinary},\\
  \varphi(D_i)/D_i,&i\text{ exceptional}.
 \end{cases}
\]
At an ordinary index the degree after substitution is at most
$mQ/D\le \varphi(D)Q/D$; at an exceptional index it is at most
$2\varphi(D)Q/D$. Thus every irreducible factor of $(M(z)-d_i)/B$
over $\mathbb Q$ has degree at most $2Q\rho_i$.
For positive integral $z$ in the required class with $M=M(z)>d_*$
the numerical bound is
\begin{equation}\label{factor}
 \log P^+((M-d_i)/B)\le
 \max\{\log d_i,\rho_i\log M+D_i\log 2\}.
\end{equation}
Indeed $M/d=(a(z)\sqrt d)^{2D}$. Use $1+x\le2x$ for $x\ge1$
in the two bounds above and include the factor $d$ in $M-d$.
Division by $B$ introduces no new prime.

\subsection{Locating the run}

Put $Y=\log_2 X$. Suppose $r\to\infty$, $r=O(\sqrt Y)$,
$\log B,\log d_*=O(r)$ and $\log Q\le\gamma Y$ for a fixed
$0<\gamma<1-\delta$. Then $\log M_0\ll Qr^2=o(\log X)$, so
the positive real solution of $M(z_*)=BX+d_*$ satisfies
$\log z_*\ge(\log X)^{1-\gamma}/3$ for all large $X$.
Write $\varepsilon_X=\exp(-(\log X)^\delta)$. Take any integer
$z\equiv w^{-k'}\bmod B$ in
\[
           z_*\le z\le z_*\left(1+\frac{\varepsilon_X}{8Q}\right).
\]
Since $(1+\varepsilon_X/(8Q))^{2Q}\le\exp(\varepsilon_X/4)
\le1+\varepsilon_X/2$, the starting point $n=F(z)$ satisfies
\[
  0\le n-X\le(X+d_*/B)\varepsilon_X/2\le X\varepsilon_X .
\]
The logarithm of the interval length divided by $B$, that is,
$\log(z_*\varepsilon_X/(8QB))$, is at least
$(\log X)^{1-\gamma}/4$ for large $X$. Different $z$ give different
starting points. If $\gamma<1-\max(\delta,\tau)$ there are at
least $\exp((\log X)^\tau)$ such points.
Since $\log M=\log n+O(r)$, \eqref{factor} gives uniformly in $i$
\begin{equation}\label{uniform}
 \frac{\log P^+((M-d_i)/B)}{\log n}
 \le \rho_i+O((Q+r)/\log X)=\rho_i+o(1/r).
\end{equation}

\section{Distribution of primes and proofs of the lower bounds}

\begin{proof}[Proof of \cref{main,inter}]
Write $r=\lfloor cY^a\rfloor$, allowing $a=1/2$ in \cref{main}.
Put $h=5/18$. For $a=1/2$ take $\eta$ so small that
$(h+11\eta)c^2<1-\max(\delta,\tau)$; for $a<1/2$ take $\eta=1/200$.
Use \cref{shifts}. Treat $s,t$ as exceptional. Fix two coprime
odd integers $D_s,D_t$ with $\varphi(D_j)/D_j<1/2$ for each of
them. These exist by divergence of the sum of reciprocals of the
primes, using two disjoint finite sets of odd primes. For large $r$
their primes divide $B$, hence no $d_i$.

From the primes in
\[
              r(\log r)^2<p\le Y/(\log Y)^2
\]
remove those dividing any $d_i$. The mass in reciprocals removed up
to $r^2/\log r$ is $o(1)$ by \eqref{loss}. From $r^2/\log r$ up
to $r^2$ the entire reciprocal mass is $o(1)$ by Mertens' theorem,
and above $r^2$ the loss is $O(1/\log r)$ since
$\sum_i\log d_i=O(r^2)$. The remaining mass is
\[
 \log\log(Y/(\log Y)^2)-\log\log(r(\log r)^2)+o(1)
                  =\log(1/a)+o(1).
\]
Assign each prime to the group with least current reciprocal mass
among $r-2$ groups. The final spread is at most the largest individual
weight, which is $o(1/r)$, by induction. At ordinary indices multiply
$\mathrm{sf}(d_i)$ by the product of the group's primes to obtain
$D_i$. The $D_i$ are odd and pairwise coprime, and
\[
 \log Q\le (h+11\eta)r^2+O(Y/(\log Y)^2),\qquad
 \max_i\rho_i\le \frac12
       \exp\left(-\frac{\log(1/a)-o(1)}{r}\right).
\]
The two fixed exceptional ratios are eventually smaller than the
right hand side. The first estimate permits a fixed $\gamma<1-\max(\delta,\tau)$.
Since $\lambda<\log(1/a)$, expansion of the second bound to first
order in $1/r$ and \eqref{uniform} give \eqref{smooth}. The limsup
assertion follows by letting $c$ tend to $\sqrt{18/5}$.
\end{proof}

For the unconditional degree bound in \cref{endpoint} no auxiliary
prime groups are needed. Take the same two exceptional exponents
and $D_i=\mathrm{sf}(d_i)$ otherwise. Then $\rho_i\le1/2$ throughout
and $\log(2Q)\le(h+11\eta)r^2+O(1)$. Now let $\eta$ tend to zero
after taking the limsup.

\subsection{Fixed exponents: separate shifts or opposite pairs}

\begin{proof}[Proof of \cref{fixed}]
Take $r=\lfloor b\log_4 X\rfloor$ and $Y=\log_2 X$. In each
construction below there are $O(r)$ nonzero shifts of magnitude
at most $\exp(O(r))$. From the primes in $(r^3,\sqrt Y]$ remove
those dividing any of these shifts. The available reciprocal mass is
\begin{equation}\label{fixedmass}
 \log\log\sqrt Y-\log\log(r^3)+o(1)=(1+o(1))\log_4 X .
\end{equation}
Indeed the removed primes have total logarithmic size $O(r^2)$
and each has reciprocal at most $r^{-3}$. The sum of the
logarithms of all available primes is $O(\sqrt Y)$.

First suppose $1/b>\log(1/(2\alpha))$. Set
$B=8\prod_{3\le p\le r}p$ and $d_i=1+(i+1)B$.
These shifts are pairwise coprime and congruent to one modulo $B$.
Use only ordinary indices and distribute the primes as before in
$r$ groups. Then $\max_i\rho_i\le\tfrac12\exp(-1/b+o(1))<\alpha$
with a fixed margin, and $\log Q=O(r^2+\sqrt Y)=o(Y)$.
Thus \eqref{uniform} applies with any fixed
$0<\gamma<1-\max(\delta,\tau)$.

Next suppose $2/b>\log(1/\alpha)$. Put $m=\lceil(r-1)/2\rceil$
and take the $2m+1$ shifts $-m,\ldots,0,\ldots,m$. Use $m$ groups,
one per positive magnitude $j$, letting $D_j$ be the product of
its primes alone. Then
\[
       \max_j\varphi(D_j)/D_j\le\exp(-2/b+o(1))<\alpha .
\]
Set $Q=\prod_{j=1}^m D_j$ and form $M(z)$ using just the positive
magnitudes $d_j=j$, $1\le j\le m$, in the exponent construction of
\cref{factorsection}. There is no congruence to enforce here:
$B=1$ and every index is treated by ordinary cyclotomic factorization,
so the hypothesis $8\mid B$ used for quadratic splitting is unnecessary.
For each $j$ the pair $M(z)\pm j$ is
$j((j a_j(z)^2)^{D_j}\pm1)$. Since $D_j$ is odd, the plus sign
uses $\Phi_{2e}$ for $e\mid D_j$ with $\varphi(2e)=\varphi(e)$.
Thus both signs obey the exceptional bound with the same $D_j$.
For the middle term $M(z)$ one has
$P^+(M(z))\le\max(m,z)$ and $\log z\le\log M(z)/(2Q)$, with
$Q\to\infty$. Apply the interval argument of \cref{factorsection}
to $M(z_*)=X+m$, using $\log Q=O(\sqrt Y)$ and $B=1$.
This gives \eqref{window} for $n=M(z)-m$ with the asserted
multiplicity. Since $2m+1\ge r$, the first $r$ terms suffice. At least one of the two
strict inequalities on $b$ holds by hypothesis.
\end{proof}

To see \eqref{variable}, take $m=\lceil(r-1)/2\rceil$ in the
paired construction. Formula \eqref{fixedmass} still holds, so each
group has mass at least $(2-o(1))\log_4 X/r$. The error
$O((Q+r)/\log X)$ in the numerical exponent is negligible compared
with $\exp(-2\log_4 X/r)$ since $\log Q=o(Y)$. The middle exponent
$1/(2Q)$ is negligible as well, since $Q$ is the product of all primes
in $(r^3,\sqrt Y]$ and $\log Q\sim\sqrt Y$.

\begin{proof}[Upper bounds for the minima in \cref{phase}]
Fix $\epsilon>0$, set $\nu=(1+\epsilon)\mu_\alpha$ and take $Y=\exp(\exp(\nu r))$ for each $r$.
The calculation in \eqref{fixedmass} now gives reciprocal mass
$\nu r-O(\log\log r+1)$, since $\log\log Y=\nu r$.
Use the separate construction if $\alpha\ge1/4$ and the
opposite-pair construction otherwise. The relative error in the mass
is uniform since $\nu$ is bounded below by a positive constant.
In the first case each group has mass at least
$(1+\epsilon/2)\log(1/(2\alpha))$, and in the second at least
$(1+\epsilon/2)\log(1/\alpha)$, for large $r$. Both give the
degree test for $k=2Q$ by the polynomial factorizations above
(the middle monomial has linear factors). The rational shift in the
first construction is $-d_{r-1}/B$ and in the second it is $-m$.
Their heights are at most $\exp(O(r))$, and $\log k=O(\sqrt Y+r^2)$
gives $\log_3 k\le \nu r+O(1)$. Let $\epsilon\downarrow0$.
\end{proof}

\section{Necessary conditions on the translates}\label{necessary}

For the converse arguments I return to \eqref{test}. From now on
$d_i=A+iB$ may have either sign and $C=|a|B$ denotes a positive
rational number. I omit the at most one zero shift from sums
and sets involving $m_i$. Define
\[
 m_i=\gcd\big(k,(v_p(|d_i|/C))_{p\ {\rm prime}}\big).
\]
Thus $m_i$ is the largest divisor of $k$ for which $|d_i|/C$
is a rational $m_i$-th power. In particular $m_i=k$ if $|d_i|=C$.

\begin{lemma}\label{ram}
If $m_i$ is odd, the largest irreducible degree of $F(T)+i$ is at
least $k\varphi(m_i)/(2m_i)$. If in addition \eqref{test} holds and
$\varphi(m_i)>\theta m_i$, every prime $p$ for which $v_p(|d_i|/C)$
is odd divides $m_i$. In this second case $k/m_i$ is even and
$\mathbb Q(\zeta_{m_i})$ contains a square root of $-d_i/(aB)$.
\end{lemma}
\begin{proof}
Write $m=m_i$, $t=k/m$, $|d_i|/C=z^m$ with $z>0$ rational, and
let $\sigma$ be the sign of $-d_i/(aB)$. Choose
$\xi=\sigma\zeta_m$ with $\zeta_m$ a primitive $m$-th root of unity.
Then $\xi^m=\sigma$ and $K=\mathbb Q(\xi)=\mathbb Q(\zeta_m)$.
For a root $\beta$ of $T^t-\xi z$ one has
$K\subseteq\mathbb Q(\beta)$ and $\beta^k=\sigma z^m$. Thus
$[\mathbb Q(\beta):\mathbb Q]=h\varphi(m)$ for $h=[K(\beta):K]$.

Let $f$ be the monic minimal polynomial of $\beta$ over $K$.
Each root is $z^{1/t}$ times a root of unity. Hence a nonzero
coefficient of $T^{h-j}$ in $f$ implies that $z^{j/t}$ belongs to a
cyclotomic field: divide the coefficient by the corresponding nonzero
signed sum of roots of unity. A positive real element of a cyclotomic
field with a positive integral power in $\mathbb Q$ has rational
square. Indeed, all its conjugates are real since complex conjugation
commutes with the Galois group, and all have the same absolute value.
Thus $z^{2j/t}\in\mathbb Q$. By the definition of $m$ one has
$\gcd(t,(v_p(z))_p)=1$, so $t\mid 2j$.

Taking the constant term gives $t\mid 2h$, proving the first
assertion. Under the additional hypotheses,
$h\varphi(m)\le\theta k<t\varphi(m)$, whence $2h=t$.
No $0<j<h$ can then satisfy $t\mid 2j$. Consequently $f(T)=T^h+c$
for some $c\in K$, with $c^2=\beta^t=\xi z$.
In particular $(c^m)^2=\sigma z^m=-d_i/(aB)$.
For $p\nmid m$ the extension $K/\mathbb Q$ is unramified at $p$.
Taking valuations at a prime above $p$ in this last identity shows
that $v_p(|d_i|/C)$ is even.
\end{proof}

\begin{lemma}\label{sparse}
For every prime $\ell$ let $I_\ell=\{i:d_i\ne0,\ \ell\mid m_i\}$.
Uniformly in $k,a,b$ and $\ell$ one has $|I_\ell|\ll r\Delta_r^2$.
\end{lemma}
\begin{proof}
For odd $\ell$, three equally spaced indices in $I_\ell$ whose
terms have the same sign would give three distinct positive rational
$\ell$-th powers in arithmetic progression after division by the first
term. Clearing denominators by an $\ell$-th power contradicts
\citet{DM}. Apply the bound $O(r\exp(-c(\log r)^{1/6}/\log\log r))$
of \citet{Rag} for three-term progression-free sets to each sign.
This is $O(r\Delta_r^2)$ for large $r$. For $\ell=2$ split by sign.
On each side all $|d_i|$ in $I_2$ have the same squarefree part $s$.
Multiplication by $s$ makes them squares in an integer progression
of length at most $r$. The bound $O(r^{2/3+o(1)})$ of \citet{BGP}
suffices, reversing the progression if necessary.
\end{proof}

\section{Why the coefficient changes at one quarter}

\begin{proof}[Lower bounds in \cref{phase}]
Put $w(p)=-\log(1-1/p)$, and for each nonzero shift put
$W_i=\sum_{p\mid m_i}w(p)=\log(m_i/\varphi(m_i))$.
The total weight of distinct primes available is bounded by
\begin{equation}\label{available}
 W(k)=\sum_{p\mid k}w(p)\le\log_3 k+O(1)\qquad(k\ge16).
\end{equation}
This follows by splitting at $\log k$ and using Mertens' theorem
below the split and $\omega(k)\le\log k/\log 2$ above it.
For any fixed $D>0$ put $U=2\exp(r^D)$. With no height restriction,
\cref{sparse} gives
\begin{equation}\label{smallweight}
 \sum_{p\le U}|I_p|w(p)
       \ll r\Delta_r^2\log\log U=o(r).
\end{equation}

\emph{Distinct magnitudes.}
If the nonzero $|d_i|$ are distinct then, apart from $o(r)$ indices
in $I_2$ or at zero, \cref{ram} requires
$W_i\ge\log(1/(2\alpha))$. When $H\le\exp(\exp(r^D))$,
every prime $\ell>U$ occurs in at most one $m_i$. Indeed a repeated
prime gives a ratio of distinct magnitudes $(u/v)^\ell>1$ in
lowest terms, so $2^\ell\le u^\ell\le H$. By
\eqref{available} and \eqref{smallweight},
\[
         (r-o(r))\log(1/(2\alpha))\le\log_3 k+o(r).
\]

\emph{Opposite shifts.}
If two magnitudes agree then $2A=-(i+j)B$ for distinct indices.
Consequently $B\le2$ and $H\le2r$. I claim that for all but $o(r)$
indices $W_i\ge\log(1/\alpha)$. Remove $I_2$ and the zero term.
At any remaining index with $W_i<\log(1/\alpha)$,
\cref{ram} forces the parity of $v_p(d_i)$ to match that of
$v_p(C)$ for every odd $p$ not dividing $m_i$.

Fix a finite set of odd primes $\mathcal P$. The union of $I_p$ for
$p\in\mathcal P$ has size $o(r)$. Outside it, when $v_p(C)$ is even
one must at least avoid valuation one; when it is odd one must
have $p\mid d_i$. As $p\nmid B$, either condition has density at
most $1-1/p+1/p^2$ modulo $p^2$. The Chinese remainder theorem bounds
the upper proportion of the exceptional indices by
$\prod_{p\in\mathcal P}(1-1/p+1/p^2)$ in the limit $r\to\infty$.
Letting $\mathcal P$ increase proves the claim. Each $\ell>U$ can
occur at most twice, since it cannot link distinct magnitudes.
Thus
\[
            (r-o(r))\log(1/\alpha)\le 2\log_3 k+o(r).
\]
These bounds are uniform: the exceptional sets in the two cases
were estimated independently of $\alpha$, and $\mu_\alpha\ge
\mu_{\alpha_0}>0$. This completes the proof with the height restriction.

\emph{Removing the height restriction.}
Only the distinct-magnitude case remains. Suppose along a sequence
that $\log_3 k\le(1-\epsilon)\mu_\alpha r$ for some $\epsilon>0$.
Take $D=1$ in \eqref{smallweight}. Call an index marked if it
belongs to some $I_\ell$ with $\ell>U$ and $|I_\ell|\ge2$.
If $M$ indices are marked, the preceding count on the remaining
indices outside $I_2$ gives
\[
 (r-M-o(r))\mu_\alpha
 \le (r-M-o(r))\log(1/(2\alpha))
 \le W(k)+o(r)\le (1-\epsilon)\mu_\alpha r+o(r).
\]
Since $\mu_\alpha\ge\mu_{\alpha_0}>0$, at least
$\epsilon r/2$ indices are marked for large $r$.

For every marked $i$ there is $j\ne i$ with
$|d_i|/|d_j|$ a rational $\ell$-th power, $\ell>U$. Since
$\gcd(d_i,d_j)\mid i-j$, writing the ratio in lowest terms gives
\[
       \operatorname{rad}(|d_i|)\le r H^{1/U},
       \qquad H\ge2^U .
\]
Choose three marked indices $i<j<l$ of the same sign. The identity
\[
      (l-j)|d_i|+(j-i)|d_l|=(l-i)|d_j|
\]
gives a primitive triple on division by the common divisor, at most
$r^3$ since $\gcd(d_i,d_l)\le r$ and each coefficient
on the left is at most $r$. The middle magnitude $|d_j|$
is at least $H/(2r)$: either $B\ge H/(2r)$ and a smaller magnitude
of the same sign lies at least $B$ away, or all magnitudes exceed
$H/2$. Consequently
\[
        w\ge H/(2r^4),\qquad \operatorname{rad}(uvw)\le r^6 H^{3/U}.
\]
The quality tends to infinity since $\log H\ge U\log 2$.
This proves the assertion under bounded quality.
\end{proof}

\section{The endpoint lower bound}

I now prove the remaining assertions of \cref{endpoint}.
I treat the weaker test with $\theta=1-\Delta_r$
and $\log k\le r^{A_0}$ for any fixed $A_0>0$. Call an index with $d_i\ne0$ good if $m_i$ is odd
and $\varphi(m_i)>\theta m_i$. All but $o(r)$ indices are good:
by \cref{sparse} and \eqref{available},
\[
 \sum_{d_i\ne0}\log(m_i/\varphi(m_i))
       =\sum_{p\mid k}|I_p|w(p)
       \ll r\Delta_r^2\log\log r=o(r\Delta_r),
\]
where $w(p)=-\log(1-1/p)$ as before (for $k<16$ the total prime
weight is bounded). Each failure of the totient condition costs
at least $-\log\theta\ge\Delta_r$, and $|I_2|=o(r)$.

For all sufficiently large $r$ every prime $p\ge 3$ has
$v_p(C)$ even. Otherwise every good index with $p\nmid d_i$
would belong to $I_p$ by \cref{ram}, although at most $r/p+1$
terms are multiples of $p$ and $|I_p|=o(r)$ (with $I_p$ empty
if $p\nmid k$). In particular, if $v_p(d_i)=1$ for an odd prime
then $m_i$ must be odd, even at an index that is not good.

Since a prime $p>r$ divides at most one nonzero term, \cref{ram}
gives the following useful budget:
\begin{equation}\label{budget}
 \sum_{d_i\ne0}\log\mathrm{sf}(d_i)
 \le \log k+O(r\log r)+o(r)\log H .
\end{equation}
Indeed on good indices all the primes above $r$ occurring in the
squarefree parts divide $k$ without duplication. The primes at most
$r$ contribute at most $\sum_{p\le r}(r/p+1)\log p=O(r\log r)$,
and each remaining index costs at most $\log H$.

\subsection{The height of the progression}

\begin{proposition}\label{height}
Under \eqref{test} with $\theta=1-\Delta_r$ and $\log k\le r^{A_0}$ for any fixed $A_0>0$, one has $\log H\ge(1/4-o(1))r$.
\end{proposition}
\begin{proof}
It suffices to consider $\log H\le r$.
Put $L=\sqrt{\log r}$. Consider primes
\[
                 r/L<p\le r/3,\qquad p\nmid B .
\]
Among the first three multiples of $p$ in the progression at most
one is divisible by $p^2$, since after division by $p$ the step is
$B$. This includes a possible zero. Thus at least two indices
have valuation one.

I first bound the number of distinct non-good indices of valuation
one for any such prime. If an index $i$ has $v_p(d_i)=1$ and
$\ell\mid m_i$ is prime, then $\ell$ is odd. For every $j\in I_\ell$
one has $v_p(d_j)\equiv v_p(d_i)\pmod\ell$ by the rational power
conditions. Hence $p\mid d_j$ and $|I_\ell|\le L+1$.
Every non-good index in question costs at least $\Delta_r$ in
$\log(m_i/\varphi(m_i))$. The number of these indices is therefore
at most
\[
    \frac{L+1}{\Delta_r}\sum_{\ell\mid k\ {\rm prime}}
                     \log\frac{\ell}{\ell-1}
         \ll L\Delta_r^{-1}\log\log r=r^{o(1)} .
\]
This counts indices, not incidences: one index might account for
many large primes.

Add to these exceptional indices a single index minimizing $|d_i|$.
Every remaining term has $|d_i|\ge B/2$. For any two remaining
terms the ratio of the larger absolute value to the smaller is at
most $1+2r$. If both are good and have valuation one at $p$ then
$p$ divides both $m_i$ by \cref{ram}. If their magnitudes differ,
the ratio is $(u/v)^p$ in lowest terms with $u>v$ and $u^p\le H$.
Thus
\[
 \log(1+2r)\ge p\log(u/v)\ge p/u
            \ge (r/L)\exp(-L),
\]
which is impossible for large $r$.
Thus at most two valuation-one indices can be outside
the exceptional set, since any given magnitude occurs at most twice.

First take $r/L<p\le r/6$. If $p\nmid B$, among the first six
multiples at least five have valuation one, so two exceptional
indices are congruent modulo $p$. Each pair of exceptional indices
accounts for at most one such prime since $(r/L)^2>r$. Thus all
but $r^{o(1)}$ primes in this range divide $B$. In particular their
product over the primes dividing $B$ has logarithm at least
$(1/6-o(1))r$, by the prime number theorem.

I can now rule out two good valuation-one indices for any prime
$r/L<p\le r/3$, without excluding even the smallest term.
Indeed if they exist, the ratio of their magnitudes is $(u/v)^p$
in lowest terms, with $\max(u,v)\le e^L$. Let $\sigma$ be the
sign of the ratio of the signed terms. For every prime $q\mid B$
in $(r/L,r/6]$ with $q\not\equiv1\bmod p$, reduction modulo $q$
gives $u^p\equiv\sigma v^p\bmod q$, since the terms are equal
units modulo $q$. Thus $u\equiv\sigma v\bmod q$ by bijectivity
of the power map. At most $O(L)$ primes are lost to the excluded
congruence, so the product of the remaining primes exceeds $2e^L$.
It divides $u-\sigma v$, forcing equality of the original signed
terms, a contradiction.

For $r/L<p\le r/4$ with $p\nmid B$, at least three of the first
four multiples have valuation one. At least two of these are
therefore non-good. The same exceptional-pair count and the prime
number theorem give $\log B\ge(1/4-o(1))r$.
Finally $H\ge(r-1)B/2$.
\end{proof}

\subsection{An explicit cubic identity}

\begin{proof}[Proof of the quality assertion in \cref{endpoint}]
By \cref{height} and \eqref{budget},
$\sum_{d_i\ne0}\log\mathrm{sf}(d_i)=o(r\log H)$.
There are $\gg r$ consecutive terms of one sign and magnitude at
least $H/2$ near an endpoint attaining $H$, since $(r-1)B\le2H$.
Among these one can choose 61 consecutive terms whose total
logarithmic squarefree part is $o(\log H)$, by averaging over
disjoint blocks. Call their magnitudes $x_j=x_0+jD$, $0\le j\le60$,
where $D=\pm B$ and $(x_0,D)=1$.

The following identity uses five terms:
\begin{equation}\label{cube}
       x_0^3+4x_{15}^2x_{60}=5x_{30}^2x_{12}.
\end{equation}
It follows by expanding, or by putting $z=3+60D/x_0$ in
$(z-1)^2(z+2)-(z+1)^2(z-2)=4$.
Divide the three terms of \eqref{cube} by their common divisor.
It is at most $(4\cdot15^2\cdot60)^3$ since $(x_0,x_j)\mid j$ for $j>0$.
The resulting primitive triple has $w\asymp H^3$ and
\[
 \operatorname{rad}(uvw)
 \le 10\prod_{j\in\{0,12,15,30,60\}}\operatorname{rad}(x_j)
 \le H^{5/2+o(1)},
\]
since $\operatorname{rad}(x)^2\le x\,\mathrm{sf}(x)$.
This gives the stated quality.
\end{proof}

\subsection{The conditional constant}

For completeness I give the particular consequence of $abc$ needed
here by finite differences, so no uniform conjecture for forms of
growing degree is required.

\begin{lemma}\label{block}
Assume $abc$. Fix an integer $h\ge3$ and $\epsilon>0$. Suppose
$x_j=x+jD$ for $0\le j<h$ are positive integers with $(x,D)=1$,
$D\ne0$, and $Z=\max_j x_j$. Then
\[
 \prod_{j=0}^{h-1}\operatorname{rad}(x_j)
       \gg_{h,\epsilon} Z^{h-2-\epsilon}.
\]
\end{lemma}
\begin{proof}
Put $N=2^{h-2}$ and let $U,V$ be the products of
$x_j^{\binom{h-1}{j}}$ over even and odd $j$, respectively. Both
have degree $N$ in $x,D$ and $(U,V)=O_h(1)$, since
$(x_i,x_j)\mid i-j$. As an identity of integer forms,
\[
 U-V=D^{h-1}G(x,D),\qquad \deg G=N-h+1.
\]
Indeed the formal logarithm of $U(1,t)/V(1,t)$ vanishes to order
at least $h-1$ by the alternating binomial sums of $j^s$ for
$s<h-1$. Homogenization gives the assertion. Also $U\ne V$:
the $(h-1)$-st finite difference of $\log(x+jD)$ is nonzero
by the constant nonzero sign of the corresponding derivative
on $0\le j\le h-1$.

One has $\max(U,V)\gg_h Z^N$, since all terms except possibly
the smaller endpoint are at least $Z/(h-1)$ and one of the two
products avoids that endpoint. Apply $abc$ to $U,V,|U-V|$ after
removing the bounded common divisor. For any $\tau>0$ this yields
\[
 Z^{N/(1+\tau)}\ll_{h,\tau}
 \operatorname{rad}(UV(U-V))
 \ll_h Z^{N-h+2}\prod_j\operatorname{rad}(x_j),
\]
using $|D|\le Z$ and $|G(x,D)|\ll_h Z^{N-h+1}$.
Taking $\tau$ sufficiently small proves the lemma.
\end{proof}

\begin{proof}[Proof of the conditional bound in \cref{endpoint}]
It suffices to treat $\log k\le r^2$.
Fix an integer $h>6$ and split the nonzero terms into constant-sign blocks of
length $h$, omitting $O(h)$ terms. Apply \cref{block} with
$\epsilon=1$ to the absolute values in each block. Its maximum $Z$
is at least $H/(2r)$: either $B\ge H/(2r)$, or every magnitude
exceeds $H/2$. Using $\operatorname{rad}(x)^2\le x\,\mathrm{sf}(x)$
gives a contribution of at least
$(h-6)\log Z-O_h(1)$ to the logarithmic squarefree sum.
Indeed twice the logarithm of the product of radicals is at least
$2(h-3)\log Z-O_h(1)$, while $\sum_j\log x_j\le h\log Z$
within the block. The discarded terms have nonnegative contributions.
Taking $r\to\infty$ first and then $h\to\infty$, and using
\cref{height}, gives
\[
        \sum_{d_i\ne0}\log\mathrm{sf}(d_i)=(1+o(1))r\log H .
\]
By \eqref{budget}, $\log k\ge (1-o(1))r\log H$. A final application
of \cref{height} proves the bound.
\end{proof}

\section{The gain just below the square root}\label{gainsection}

\begin{proof}[Proof of \cref{gain}]
For the upper bound on the required degree, take any
$2\le u<\infty$ with $\log u>\lambda$. Repeat the construction
of \cref{main,inter} with $Y=r^u$ in the choice of primes.
The reciprocal mass is $\log u+o(1)$ and the resulting polynomial
passes \eqref{test} for $\theta=(1-\lambda/r)/2$. It has
$\log k=O(r^u)$ and $H\le e^r$. Let $u$ decrease to
$\max(2,e^\lambda)$.

Conversely, suppose $\log k\le r^u$ for a fixed $u\ge 1$.
I show $u\ge e^\lambda$. The proof of \cref{height} applies since
the present test is stronger than its hypothesis. In particular
$H\ge\exp((1/4-o(1))r)$ and there are no opposite shifts for large
$r$, since these would give $H\le 2r$.

First let $H\le e^r$. For any prime $\ell>(\log r)^2$ two indices
in $I_\ell$ would give a ratio of magnitudes $(u_1/v_1)^\ell$
in lowest terms with $\max(u_1,v_1)\le\exp(r/\ell)$.
By the proof of \cref{height}, primes $q\le r/6$ dividing $B$
have total logarithmic weight at least $(1/6-o(1))r$.
Omitting $q\equiv1\bmod\ell$ costs $O((r/\ell+1)\log r)=o(r)$.
As in that proof their remaining product divides
$u_1-\sigma v_1$ for the sign $\sigma$ of the ratio, which is
impossible. Thus $|I_\ell|\le1$ for every such $\ell$.

Without a height restriction, suppose primitive triples have bounded
quality. Mark every index sharing a prime $\ell>(\log r)^2$ with
another index. If at least five are marked, choose three of the same
sign. The triple constructed at the end of the proof of \cref{phase}
now satisfies
\[
  w\ge H/(2r^4),\qquad \operatorname{rad}(uvw)
      \le r^6 H^{3/(\log r)^2},
\]
where in this display $u,v,w$ denote the entries of the triple.
This contradicts bounded quality along any unbounded sequence of
such $r$, by the lower bound on $H$. Hence at most four indices
need to be removed.

In either case remove these possible exceptions, the zero shift and
all indices belonging to $I_p$ for $p\le r$. For $p\le(\log r)^2$
the loss is $o(r)$ by \cref{sparse}, and for the remaining primes
it is at most $\pi(r)=o(r)$ after the exceptions have been removed.
For each surviving index \cref{ram} requires
$W_i\ge-\log(1-\lambda/r)\ge\lambda/r$.
Primes above $r$ occur at most once among the surviving indices.
Consequently
\[
 \lambda-o(1)\le\sum_{r<p\le r^u}-\log(1-1/p)
      +O\left(\frac{\log k}{r^u\log r}\right)
      =\log u+o(1).
\]
Here the tail was bounded by counting the primes above $r^u$
dividing $k$. This proves the claimed lower bound $e^\lambda$ on
the limiting degree exponent. Under $abc$ the additional lower
bound $2$ follows from \cref{endpoint}.
\end{proof}

\section{An exact test at a fixed rational shift}\label{normal}

I now specialize to the half-degree test. The step and the intercept
are not interchangeable: the prime factors of the step do not appear
in any shift. The following criterion eliminates the leading coefficient
and the polynomial factorization from the search for a smaller degree.

Let $b=A/B$ be reduced, $B>0$, $d_i=A+iB$, $H=\max_i|d_i|$.
Denote by $K(b;r)$ the least $k\ge16$ for which some $a\ne0$
passes \eqref{test} with $\theta=1/2$ at this $b$.
As before $K(b;r)=+\infty$ if the set is empty.
For the moment suppose $4\mid B$. Form a graph on the $r$ indices
by joining $i$ to $j$ if
$\gcd(\mathrm{sf}(d_i),\mathrm{sf}(d_j))>1$. For a vertex cover $E$
(a set meeting every edge), put
\[
 N_E=\prod_{i\notin E}\mathrm{sf}(d_i).
\]
Its factors are pairwise coprime. For odd $N$ define
\[
 P_e(N)=\min\left\{\prod_{j=1}^e q_j:
 \begin{array}{l}
 q_j\text{ odd, squarefree, pairwise coprime},\\
 (q_j,N)=1,\quad \varphi(q_j)/q_j\le1/2
 \end{array}\right\},
 \qquad P_0(N)=1 .
\]
This is a finite minimization in effect. Disjoint groups of sufficiently
many allowed primes give an initial bound by Mertens' theorem.
For a fixed number of primes in the product one need only partition
the first that many odd primes not dividing $N$: replacing a used
prime by a smaller unused one lowers both the product and the relevant
totient ratio. Stop when the product of these first primes exceeds
the initial bound.

Define the score
\begin{equation}\label{score}
 S(b;r)=2\min_{E\ {\rm vertex\ cover}}N_E P_{|E|}(N_E)
 \quad(4\mid B),\qquad S(b;r)=+\infty\quad(4\nmid B).
\end{equation}

\begin{theorem}\label{exact}
For all sufficiently large $r$, uniformly for $H\le\exp(3r/10)$,
\[
 \min\{K(b;r),\exp(r^2)\}=\min\{S(b;r),\exp(r^2)\}.
\]
Whenever $K(b;r)<\exp(r^2)$ a minimizing cover can be taken
of size at most $(\log\log r+O(1))/\log2$.
\end{theorem}

\begin{proof}
Suppose first that a test succeeds with $k<\exp(r^2)$. I use the
notation of \cref{necessary}. By the proof of \cref{height},
the odd primes up to $x=r/4$ dividing $B$ have logarithmic
weight $(1/4+o(1))r$. Thus there are no zero shifts or equal
magnitudes, since either event would give $B\le2$.

\emph{The square class.}
Use the good indices from the weaker test in \cref{height}.
The argument there for $v_p(C)$ also applies at $p=2$: at least
$r/2-1$ terms are odd when $B$ is odd, and all are odd otherwise.
If $v_2(C)$ were odd, a good odd term would force $2\mid m_i$ by
\cref{ram}. Hence $C=|a|B$ is a rational square.
If $B$ were odd, $r/4+O(1)$ indices would have $v_2(d_i)=1$,
again impossible at a good index. Thus $B$ is even.

There is also a sign restriction. At a good index \cref{ram}
places a square root of $-d_i/(aB)$ in $K=\mathbb Q(\zeta_{m_i})$.
Since $C$ is a square, this is equivalent to
$\sqrt{-\operatorname{sgn}(a)d_i}\in K$. The field $K$ is unramified at 2; the quadratic discriminant
formula therefore gives
\[
             -\operatorname{sgn}(a)d_i\equiv1\pmod4 .
\]
This also holds for a trivial square class, since $d_i$ is odd.
The congruence holds at all but $o(r)$ indices, so $4\mid B$.
Also $k$ is even by \cref{ram} at any good index.

\emph{No odd prime is shared.}
If an odd prime $\ell$ divides $m_i,m_j$ at distinct indices, write
$|d_i|/|d_j|=(u/v)^\ell$ in lowest terms, so that
$\max(u,v)\le\exp(3r/(10\ell))$. As in \cref{height}, every odd
prime $q\le x$ dividing $B$ with $q\not\equiv1\bmod\ell$ divides
$u-\sigma'v$, where $\sigma'$ is the sign of $d_i/d_j$.
The product of these primes has logarithm at least
$(1/2-o(1))x$, uniformly in $\ell$. For $\ell=3,5,7$ this follows
from the prime number theorem in fixed progressions. For
$11\le\ell\le\sqrt x$ the Brun--Titchmarsh inequality \citep{MV}
bounds the omitted weight from $q\equiv1\bmod\ell$ by
\[
 \frac{2x\log x}{(\ell-1)\log(x/\ell)}
 \le\frac{4x}{\ell-1}\le0.4x.
\]
For $\ell>\sqrt x$ that weight is $O(\sqrt x\log x)$, and the total
weight of primes up to $x$ missing from $B$ is $o(r)$.
Since $1/8>1/10$, this product exceeds $u+v$, a contradiction.

\emph{From the test to a cover.}
If $m_i$ is even then $|d_i|$ is a square. If $m_i$ is odd and
$\varphi(m_i)/m_i>1/2$, \cref{ram} with $\theta=1/2$ gives
$\mathrm{sf}(d_i)\mid m_i$. Put all other indices into $E$.
By disjointness of odd primes, $E$ is a cover and the squarefree
radicals of the $m_i$ for $i\in E$ are allowed groups for
$P_{|E|}(N_E)$. Thus $k\ge S(b;r)$, and
$|E|\log2\le W(k)\le\log\log r+O(1)$ by \eqref{available}.

\emph{From a cover to a polynomial.}
Conversely take $4\mid B$ and a minimizing cover. Choose a common
sign $\epsilon$ making $d'_i=\epsilon d_i\equiv1\bmod4$.
Set $D_i=\mathrm{sf}(d_i)$ off $E$ and use the minimizing groups
on $E$. Use the even exponents $e_i$ from \cref{factorsection},
with $Q=\prod_iD_i$ and $M_0=\prod_i(d'_i)^{e_i}$. For
$a=-\epsilon M_0/B$, the translates are nonzero constant
multiples of $M_0T^{2Q}-d'_i$. The polynomial argument in
\cref{factorsection} works for signed $d'_i$ as well: the signed
squarefree part is $1\bmod4$, so the quadratic Gauss sum puts
$\sqrt{d'_i}$ in $\mathbb Q(\zeta_{D_i})$ at ordinary indices.
The exceptional indices use the usual cyclotomic factors. There is
no square-unit requirement modulo $B$ for a polynomial degree test.
The degree is exactly $S(b;r)$. It is at least 16 for large $r$.
Otherwise all but $O(1)$ indices would be ordinary with $D_i=1$,
so that $r-O(1)$ of the magnitudes would be squares. This contradicts
the bound of \citet{BGP} applied separately to each sign. Applying the necessary
bound to this minimizing polynomial, or charging $\log2$ per group
directly, gives the assertion on a minimizing cover.
\end{proof}

\subsection{The remaining minimum}

\begin{corollary}\label{reduction}
Assuming $abc$, for all sufficiently large $r$ one has the exact equality
\[
  K_{1/2}(r)=\min_{\substack{b=A/B\ {\rm reduced},\ B>0\\
                    \max_i|A+iB|\le\exp(3r/10)}} S(b;r).
\]
Moreover, for each fixed $\epsilon>0$, every translated monomial
passing the half-degree test with $\log k\le(5/18-\epsilon)r^2$
has $\log H\le(5/18-\epsilon/2)r$ for all sufficiently large $r$.
\end{corollary}
\begin{proof}
The conditional argument of \cref{endpoint} proves
$\log k\ge(1-o(1))r\log H$ whenever $\log k\le r^2$.
The upper bound there gives $\log K_{1/2}(r)\le(5/18+o(1))r^2$.
Since $5/18<3/10$, the minimizer is in the range of \cref{exact}
and below its cutoff. The same lower bound gives the last assertion.
\end{proof}

\section{The density threshold and the short representatives}\label{crt}

There are two distinct questions about the congruences in the
construction. How often do they hold in the limit over the intercept?
How early can a single solution occur? I give an exact exponential
rate for the first question and a list bound for the second.

Put $m=\lceil(\log r)^2\rceil$. For a fixed integer $B>0$, let
$\mathcal A_r(B)$ consist of the integers $A$ coprime to $B$ such
that no $A+iB$ vanishes and the squarefree parts are pairwise coprime
after deleting some set of at most $m$ indices. Write $\rho_r(B)$ for its natural
density in the positive integers. This density exists: a common prime
must be less than $r$, and truncating its valuations below $j$ leaves
only a periodic test with an uncertainty of upper density at most
$r\sum_{p<r}p^{-j}$. Primes dividing $B$ need only the coprimality
test. One can first let $j$ tend to infinity for fixed $r,B$.

\begin{theorem}\label{density}
Fix $1/4\le h\le1/3$. For every sequence of positive integers
$B_r$ with $\log B_r\le(h+o(1))r$,
\begin{equation}\label{frontier}
 \limsup_{r\to\infty}\frac{\log\rho_r(B_r)}{r}
                   \le 2h-\frac56 ,
 \qquad \log 0=-\infty .
\end{equation}
There is a sequence with $\log B_r=(h+o(1))r$ for which the limit
exists and equals $2h-5/6$. In particular, with $1/0=+\infty$,
\[
 \lim_{r\to\infty}\frac1r\log
       \min_{B\ge1}\max\{B,1/\rho_r(B)\}=\frac5{18}.
\]
The construction attaining \eqref{frontier} uses at most two deletions.
\end{theorem}

\begin{proof}
Fix a set $E$ of at most $m$ deleted indices. The number of choices
for $E$ is $\exp(o(r))$. Ignore primes at most $r/\sqrt{\log r}$
and primes dividing any nonzero difference between two indices of
$E$. Their total logarithmic weight is $o(r)$ uniformly, the second
part costing at most $m^2\log r$. Each remaining prime $p\nmid B$
can hit at most one deleted index. Among its first four multiples
at most one is divisible by $p^2$. Thus all remaining primes up to
$r/4$ must divide $B$.

For $r/4<p\le r/3$, $p\nmid B$, at least three indices are hit.
There must be a deleted multiple and a different multiple divisible
by $p^2$. Hence
\[
 A\equiv-(i+jp)B\bmod p^2,\qquad i\in E,\quad 0<|j|\le3 .
\]
This gives at most $6m$ classes modulo $p^2$.
For $r/3<p\le r/2$, $p\nmid B$, there must be either a deleted
multiple or a multiple divisible by $p^2$. This gives at most
$m$ classes modulo $p$ together with at most $r$ classes modulo $p^2$.
Their combined density is at most $(m+3)/p$ since $p>r/3$.

Let $\beta r=\sum_{p\le r/2,\ p\mid B}\log p$, and let $ur,vr$
be the logarithmic weights of the nonignored primes not dividing
$B$ in the first and second ranges, respectively. If the set is
nonempty then
\begin{equation}\label{weights}
 \beta\ge1/4-o(1),\qquad u+v=1/2-\beta+o(1),\qquad
 u\ge1/3-\beta-o(1).
\end{equation}
CRT independence in natural density gives the upper bound
$\exp(-(2u+v)r+o(r))$ for the fixed set of deletions, as
$\pi(r)\log(6m+3)=o(r)$. Summing over the deletion sets proves
the required upper bound, since $2u+v\ge5/6-2\beta-o(1)$.

Conversely take $s=\lfloor hr\rfloor$, $t=\lfloor r/3\rfloor$,
$B=8\prod_{3\le p\le s}p$, and delete $s,t$ (one index if equal).
For $s<p\le t$ impose $p^2\Vert A+(s+p)B$; for $t<p\le r/2$
impose $p\mid A+tB$. The same index inequalities as in
\cref{shifts} hold even at $h=1/4$ since $s+3(s+1)\ge r$.
For $r/2<p<r$ impose that only one index is hit. Including
coprimality with $B$, the density of this subfamily is
\[
 \frac{\varphi(B)}{B}
 \prod_{s<p\le t}\frac{1-1/p}{p^2}
 \prod_{t<p\le r/2}\frac1p
 \prod_{r/2<p<r}\frac{2p-r}{p}.
\]
The last product costs $o(r)$ in logarithmic size: for fixed
$\eta>0$ the primes up to $(1/2+\eta)r$ in this product cost at
most $(\eta+o(1))r$ using $1/p$, and the others cost $o_\eta(r)$.
Let $\eta$ decrease to zero. The prime number theorem now yields
the claimed rate. For the final limit, either $\log B\ge 5r/18$ or the uniform
upper bound \eqref{frontier} at $h=5/18$ gives
$\rho_r(B)\le\exp((-5/18+o(1))r$. The matching upper bound on the
minimum follows from the sequence constructed at the same $h$.
\end{proof}

\subsection{Listing potential improvements}

\begin{theorem}\label{list}
Fix $1/4\le h\le5/18$. Among reduced shifts $b=A/B$ of height
$H\le e^{hr}$, the number with $K(b;r)<\exp(r^2)$ is at most
\[
              \exp\big((3h/2-1/3+o(1))r\big).
\]
A list containing all of them can be generated within the same
bound on bit operations, up to the $o(1)$ in the exponent.
The list is a superset: this time bound does not include evaluation
of the scores in \eqref{score}.
\end{theorem}
\begin{proof}
By \cref{exact}, it suffices to cover all intercepts satisfying
the conditions defining $\mathcal A_r(B)$, of either sign.
Use the ignored primes and notation of \cref{density}. Enumerate
$E$ and the subset of primes up to $r/2$ dividing $B$.
There are only $\exp(o(r))$ such choices. Discard any pattern that
fails to include a required prime up to $r/4$. For each pattern
there are at most $\exp((h-\beta)r+o(r))$ multiples $B$ of the
prescribed product to check since $(r-1)B\le2e^{hr}$.
Keep only steps with the specified subset.

For each such $B$, impose all the first-range classes modulo $p^2$
by branching over at most $6m$ choices per prime. This costs
$\exp(o(r))$ branches and gives a modulus with logarithm $2ur$.
For each second-range prime choose one of two types: a deleted
multiple, or a square multiple. In the first type impose the
corresponding class modulo $p$, with at most $m$ choices.
All these choices together cost $\exp(o(r))$. Write $yr$ for
the weight of first-type primes. The logarithm of the accumulated
modulus is now $(2u+y)r$.

If the modulus is less than $e^{hr}$, take just enough second-type
primes, in increasing order, to reach that threshold, branching
over at most $r$ classes modulo $p^2$ at each step. If they run out,
retain the resulting modulus. The final logarithm in the latter
case is
\[
 (2u+2v-y)r\ge(2u+v)r\ge(5/6-2h-o(1))r\ge (h-o(1))r.
\]
Thus each final class has at most $\exp(o(r))$ representatives in
$[-e^{hr},e^{hr}]$. The logarithmic branching cost at second-type
primes is at most
\[
        \tfrac12\max(0,h-2u-y)r+o(r),
\]
since $\log r=\log p+O(1)$ and the overshoot is $O(\log r)$.
The exponent including the step enumeration is consequently at most
\[
 h-\beta+\tfrac12\max(0,h-2u-y)+o(1)
      \le 3h/2-1/3+o(1).
\]
For a positive maximum use $u\ge1/3-\beta-o(1)$; for a zero maximum
use $\beta\ge1/4-o(1)$ and $h\ge1/4$. The enumeration can use
integer cutoffs within a fixed factor of $e^{hr}$ for fixed rational
$h$, or the rounded height bound as input. All CRT operations involve
$O(r)$-bit integers and polynomial overhead per node. A final list
may retain repetitions.
\end{proof}

At $h=5/18$ the exponent in \cref{list} is $1/12$. The assertion
about density in \cref{density} cannot be substituted for an estimate
for the first representative. In fact, for $h<5/18$ the proof bounds
$e^{hr}\rho_r(B)$ by $\exp(-(5/6-3h-o(1))r)$ for every
$B\le e^{hr}$. This estimates the number of admissible intercepts averaged over
translations of an interval of length $e^{hr}$, not the count in a
specific interval about zero.
Ruling out even one sufficiently cheap representative there, or
constructing such representatives infinitely often, is what remains
open for the unrestricted endpoint.

\section*{Code and verification logs}
I used Python to check the valuations in \cref{ex:sixty}, the
coefficients in \eqref{cube}, and the local conditions in
\cref{crt} for small values of $r$. The script, its output and
instructions for reproducing these checks accompany the paper at
\url{https://github.com/marik-11/long_runs_of_smooth_integers}.

\end{document}